\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{HTML}{18374A}
\definecolor{mark}{HTML}{006B66}
\definecolor{faint}{HTML}{5F707D}
\usepackage[colorlinks=true,urlcolor=mark,linkcolor=mark,citecolor=mark]{hyperref}
\hypersetup{pdftitle={Treewidth and the d-DNNF Size of Monotone 2-DNFs},
 pdfauthor={Nuutti Kuosa},pdfsubject={Preprint, 16 December 2026},
 pdfkeywords={knowledge compilation, d-DNNF, treewidth, graph subdivisions, query lineages}}
\makeatletter
\newcommand{\ps@preprint}{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\sffamily\color{ink}%
    Treewidth and the d-DNNF Size of Monotone 2-DNFs\hfil
    \color{faint}N. Kuosa}\vskip3pt{\color{faint}\hrule height .3pt}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\small\sffamily\color{faint}Preprint\enspace$\cdot$\enspace
    16 December 2026\hfil\color{ink}\thepage}%
  \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\logb}{\log_2}
\newcommand{\wt}{\operatorname{wt}}
\title{Treewidth and the d-DNNF Size of Monotone 2-DNFs}
\author{Nuutti Kuosa}
\date{16 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \noindent{\small\sffamily\bfseries\color{mark} PREPRINT\quad\rule[-1pt]{.4pt}{8pt}\quad
  \MakeUppercase{\@date}\par}
  \vspace{3mm}
  \noindent\begin{minipage}{0.81\linewidth}
  \raggedright\huge\bfseries\color{ink}\@title\par
  \end{minipage}\par
  \vspace{3mm}
  \noindent{\large\href{https://orcid.org/0009-0003-4770-6289}{\@author}\par}
  \vspace{2mm}
  \noindent{\color{mark}\rule{\linewidth}{0.8pt}}\par}
\makeatother
\renewenvironment{abstract}{\small\noindent\textbf{Abstract.}\enspace}{\par}
\begin{document}
\maketitle
\begin{abstract}
A monotone graph 2-DNF asks whether the vertices set to one contain
an edge. For a graph of bounded degree with $N$ vertices and treewidth
$w$, we prove that the minimum d-DNNF size $s$ satisfies
$\log_2(2s)=\Omega(w^3/N^2)$. Thus linear treewidth forces exponential
size. For each fixed $k\ge1$, the query lineage $H_k$ on the complete
instance over a domain of size $m$ has d-DNNF size
$2^{\Theta(m)}=2^{\Theta(\sqrt N)}$, where $N=km^2+2m$ is the number
of variables. In general, a lower bound of $2^{\Omega(w)}$ fails.
Replacing every edge of a subcubic graph on $v$ vertices by a path of
$\lceil v\ln v\rceil$ edges gives a disjoint OR of ordered binary
decision diagrams of total size $2^{o(v)}$. For hosts of linear
treewidth, both decision-DNNFs for the function and DNNFs for its
complement require size $2^{\Omega(w)}$. We also construct two
subdivisions of the same cubic host. Moving the long paths between
two halves of a perfect matching changes the logarithm of the minimum
d-DNNF size from $o(w)$ to $\Theta(w)$ while preserving the number
of vertices, degree sequence and treewidth. The lower bound uses a
Walsh test for products across many cuts. The upper bound converts
a signed sum into disjoint cases with different variable orders.
\end{abstract}

\section{Introduction}

A subdivision preserves the treewidth of a graph of treewidth at least
two. What does it do to the cost of representing an edge query?
For a finite simple graph $G$ on $N\ge1$ vertices, give each vertex
one Boolean variable and put
\[
             F_G(x)=\bigvee_{ij\in E(G)}(x_i\wedge x_j).
\]
Call an edge \emph{violated} if both bits are one, and \emph{clean}
otherwise. The zero inputs are the independent sets. The primal graph
of this formula is $G$, up to isolated vertices. The number of
occurrences of a variable is the degree of its vertex.

A circuit in \emph{deterministic decomposable negation normal form}
(d-DNNF) consists of literals, constants, ANDs and ORs.
The children of an AND have pairwise disjoint variable sets
(decomposability). The children of an OR have pairwise disjoint
satisfying sets (determinism). Let $s(G)$ be the minimum number of
gates plus wires of such a circuit for $F_G$, counting inputs as
gates. We impose no common tree on the variable sets.

For bounded degree, Amarilli, Capelli, Monet and Senellart
\cite[Corollary 7.6]{acms} prove a $2^{\Omega(w)}$ bound for
structured deterministic circuits, where $w=\tw(G)$. Their concluding
question \cite[Section 9]{acms} asks about extending such bounds to
unstructured circuits. We first identify a regime in which the full
exponent survives.

\begin{theorem}[Lower bound]\label{th:low}
For every graph $G$ of maximum degree at most $\Delta$,
\[
                 \logb(2s(G))=\Omega_\Delta(w^3/N^2).
\]
\end{theorem}

For bounded degree and $w=\Theta(N)$ this gives $s(G)=2^{\Theta(N)}$
by the decision tree upper bound. Even for graphs of high degree
a sparse restriction can yield a sharp bound, as Section~\ref{sec:lineage}
shows for the query lineages $H_k$ of Beame et al.\ \cite{blrs17}.

An ordered binary decision diagram (OBDD) tests variables along
each path at most once in a fixed order. We count its nodes and
wires, including sinks. A decision on $x$ with continuations
$f_1,f_0$ becomes $(x\wedge f_1)\vee(\neg x\wedge f_0)$.
Neither continuation uses $x$, so this costs constant size in a
d-DNNF. A disjoint OR of such diagrams is deterministic even when
their variable orders differ.

\begin{theorem}[Subdivisions]\label{th:upper}
Let $H$ be any simple graph of maximum degree at most three on
$v$ vertices. Replace each edge by a path of $\lceil v\ln v\rceil$
edges with fresh, pairwise disjoint interiors. On the resulting
graph $G$, $F_G$ has a disjoint OR of OBDDs of total size
$2^{o(v)}$ as $v\to\infty$, uniformly over the choice of $H$.
\end{theorem}

Take hosts of linear treewidth as in Lemma~\ref{lem:hosts}.
Then $w=\Theta(v)$ and $s(G)=2^{o(w)}$. This rules out a general
$2^{\Omega(w)}$ lower bound even at maximum degree three.
On the very same formulas, a structured d-DNNF or a decision-DNNF
requires size $2^{\Omega(w)}$, as does any DNNF for the complement.
In each case the required size exceeds every fixed polynomial in
$N$ and $s(G)$ together. Section~\ref{sec:neg} derives the latter two
bounds from a known lower bound for monotone CNFs.

Our third result fixes even the host graph and the multiset of
replacement lengths. Only the assignment of lengths changes.

\begin{theorem}[One host, two sizes]\label{th:pair}
For every sufficiently large integer $b$ there is a simple cubic
bipartite Hamiltonian host $H$ on $v=12b$ vertices. Its noncycle
edges split into equal halves $M_A,M_B$ of a perfect matching.
Let $\ell$ be the least odd integer at least $\lceil v\ln v\rceil$.
Replace just $M_A$ or just $M_B$ by paths of length $\ell$ to obtain
$G_-$ or $G_+$, respectively. Both are connected bipartite subcubic
graphs with the same degree sequence and
\[
 N=v+(v/4)(\ell-1),\qquad
 w=\tw(G_-)=\tw(G_+)=\tw(H)=\Theta(v)=\Theta(\sqrt{N/\logb N}).
\]
Yet
\[
          \logb(2s(G_-))=o(w),\qquad
          \logb(2s(G_+))=\Theta(w).
\]
\end{theorem}

The endpoint sets of the long edges even differ by a rotation through
six positions along the host cycle. This refers to the endpoints
alone. The connections between them encode the distinction.

\subsection{Proof strategy and related work}

\paragraph{Lower bound.}
The proof of Theorem~\ref{th:low} uses only Sections~\ref{sec:walsh}
and~\ref{sec:reduction}.
We follow the communication approach to knowledge compilation
\cite{bcms,mvs}. A small deterministic decomposable circuit partitions
its satisfying inputs into few rectangles. The cuts can differ from
rectangle to rectangle. We choose terminals using treewidth and
find one induced matching that crosses every cut many times. Setting
all other variables to zero leaves the complement of disjointness
on that matching.

Mengel and Vinall-Smeeth \cite[Theorem 3.5]{mvs} obtain a lower
bound in a regime where each cut splits at least $0.49$ of the pairs
and satisfies a balance condition. The fraction supplied by a
treewidth argument can be much smaller. In Section~\ref{sec:walsh}
we construct a signed functional that suppresses products on every
listed cut, with a cost depending on the minimum number of split
pairs. It works for arbitrary positive fractions and allows this
fraction to decrease with the graph size. The graph reduction is
in Section~\ref{sec:reduction}.

The distinction between general DNFs and graph DNFs matters here.
In particular, van Bremen and Pote \cite{vbp} prove a separation
for general DNFs against d-Ds, which also allow internal negations.
Here every term has two positive literals, and we study the effect
of the graph on the cost of compiling that particular formula.

\paragraph{Upper bound.}
Choose a middle edge on each long path between clusters of host
vertices. The cleanliness of these middle edges is easy to check
if their endpoints can be read in pairs. Checking the rest of the
graph favors reading by cluster. The obstacle is retaining the middle
bits when changing orders.

Section~\ref{sec:sum} constructs a tree of integer sums by contracting
crossings, following ideas of Zhou and Khoruzhii \cite{zhou,kho}.
Internal values can be recovered in one order, and each leaf also
admits its own order by groups of clusters. Signed sums alone do
not yield a deterministic OR. Sections~\ref{sec:array}--\ref{sec:partition}
convert the identity into disjoint Boolean cases. Each case using the
first order can ignore one edge layer in almost every group of paths.
This separates the two portions that must be read in different orders.
Section~\ref{sec:scans} gives the actual scans and their size bounds.
Finally, Section~\ref{sec:pair} places the two constructions on the
same host.

All circuits are nonuniform. We use $\logb$ for binary logarithms
and $\ln$ for natural logarithms. Parameters local to the two
independent proofs are chosen afresh.

\section{A Walsh bound for a matching}\label{sec:walsh}
Use $m$ pairs of bits and write
\[
              D(x,y)=\prod_{i=1}^m(1-x_i y_i).
\]
A cut partitions the $2m$ bits into two sides. A rectangle is the
set of inputs satisfying one condition on each side. Its split set $J$
consists of the indices with one bit on each side.
A product across a cut is a real function $a b$ with $a,b$ depending
on their respective sides and $|a|,|b|\le1$ pointwise.

\begin{theorem}\label{th:matching}
Suppose $D$ is a sum of $M$ products, each across its own cut,
with $|J|\ge r$ for each cut, $1\le r\le m$. Then
\[
                      \ln(8M)\ge\frac{r^3}{45000m^2}.
\]
\end{theorem}

The result applies also to a disjoint cover of $1-D$ by $M-1$
rectangles, by subtracting their indicators from one and putting
the constant on any permitted cut. The matching approach of
Mengel and Vinall-Smeeth \cite{mvs} treats a large fixed fraction
of split pairs. Here the number $r$ may be much smaller than $m$.
The theorem assumes no balance of the two sides.

\paragraph{Idea.}
The two bits of each pair are correlated according to a sign.
On the split pairs, correlation suppresses the high-degree terms
of a product. We force high degree simultaneously on all listed
cuts by comparing two strings that differ sufficiently often on
each split set. A small change of probability bounds the cost of
this comparison.

\subsection{A signed test on a cube}
For a sign $z_i\in\{-1,1\}$ choose a distribution on a pair
of bits $(x_i,y_i)$ by the following matrices, with indices $0,1$ on both axes.
\[
         P_{+}=\tfrac19\begin{pmatrix}3&3\\3&0\end{pmatrix},
        \qquad
         P_{-}=\tfrac19\begin{pmatrix}5&1\\1&2\end{pmatrix}.
\]
For a sign vector $z$ take the pairs independently and denote
expectation of $f(x,y)$ by $\Phi_f(z)$. Thus
\[
  |\Phi_f(z)|\le\|f\|_\infty,\qquad
  \Phi_D(z)=\prod_{i=1}^m\frac{8+z_i}{9}
          =\mathbb E_V\chi_V(z),\qquad \chi_V(z)=\prod_{i\in V}z_i,
\]
where $V$ includes each index independently with probability $1/9$.

Let $\nu$ be a signed mass on the sign cube with
$\sum_z|\nu(z)|\le1$. Write $L(S)=\sum_z\nu(z)\chi_S(z)$.
Suppose for each prescribed split set $J$ that
\begin{equation}\label{eq:vanish}
               L(S)=0\quad\text{if}\quad |S\cap J|<q_J
\end{equation}
for a real threshold $q_J>0$.

\begin{lemma}\label{lem:prod}
For a product $a b$ on a prescribed cut with split set $J$,
\[
                 \left|\sum_z\nu(z)\Phi_{ab}(z)\right|
                                    \le 2^{-q_J}.
\]
\end{lemma}

\begin{proof}
Both marginals of either local law are $\mu=\mathrm{Bernoulli}(1/3)$.
Put $h(t)=(3t-1)/\sqrt2$. Then $1,h$ are orthonormal under $\mu$ and
$\mathbb E[h(x_i)h(y_i)]=-z_i/2$. Symmetry allows either ordering
of a split pair.

Fix all the signs outside $J$ and then fix the bits of the unsplit
pairs. The latter distribution depends only on these fixed signs.
Expand $a,b$ on the two lists of split bits in the product basis
of $1,h$ with respective coefficients $a_S,b_S$, $S\subseteq J$.
The basis function indexed by $S$ multiplies $h$ on the entries in
$S$ and ignores all other entries.
Averaging over the split pairs gives
\[
             \sum_{S\subseteq J} a_S b_S(-1/2)^{|S|}\chi_S(z)
\]
because unequal label sets have zero expectation. Each term with
$|S|<q_J$ integrates to zero against the signed mass even on the
chosen slice. Indeed its slice indicator is a linear combination of
characters supported outside $J$, so \eqref{eq:vanish} applies to their products
with $\chi_S$. The remaining sum has modulus at most $2^{-q_J}$
pointwise, by Cauchy--Schwarz and
$\sum_S |a_S|^2,\sum_S |b_S|^2\le1$. Average the unsplit bits and sum
over all slices using the total variation bound.
\end{proof}

\subsection{Choosing the signed mass}
Identify subsets of $[m]$ with their bit vectors. Let $\mathcal J$
be the family of distinct split sets, $d=|\mathcal J|$.
Fix $0<\alpha\le1/100$ and assume $\ln(8d)\le 2\alpha^2r$.
Use the following two sets of bit vectors.
\begin{align*}
 A&=\{u: |u\cap J|\ge (1/2+\alpha)|J|\text{ for all }J\in\mathcal J\},\\
 B&=\{u: |u\cap J|\le (1/2-\alpha)|J|\text{ for all }J\in\mathcal J\}.
\end{align*}
For a function $g$ of a bit vector write
$\widehat g(z)=2^{-m}\sum_u g(u)\chi_u(z)$.
Put $\nu(z)=\widehat{\ind_A}(z)\widehat{\ind_B}(z)$.
By Parseval and Cauchy--Schwarz,
$\sum_z|\nu(z)|\le 2^{-m}\sqrt{|A||B|}\le1$.
Character orthogonality also gives
\[
           L(S)=\Pr[U\in A,\ U\oplus S\in B]
\]
for a uniform bit vector $U$, where $\oplus$ is bitwise exclusive OR.
Indeed the sum over $z$ in the definition of $L$ pairs $u$ only
with $u\oplus S$. Since a bit flip changes the count on $J$ by at
most one and only flips inside $J$ affect this count, \eqref{eq:vanish} holds
with $q_J=2\alpha|J|$.

\paragraph{The value on $D$.}
Take $V$ independent of $U$, with inclusion probability $1/9$
independently at each coordinate, and set $Y=U\oplus V$.
The test gives
\[
        \sum_z\nu(z)\Phi_D(z)=\mathbb E_V L(V)
                         =\Pr[U\in A,\ Y\in B].
\]
The law $\mathbb P$ of $(U,Y)$ has independent coordinates
with probabilities $4/9,1/18,1/18,4/9$ at $00,01,10,11$.
Define a new product law $\mathbb Q$ by moving $2\alpha$ from
$01$ to $10$ at each coordinate. This gives nonnegative probabilities
since $\alpha\le1/100<1/36$. The two means are now
$1/2+2\alpha$ and $1/2-2\alpha$. By Hoeffding and a union bound,
the event $E=\{U\in A,\ Y\in B\}$ has $\mathbb Q(E)\ge
1-2d e^{-2\alpha^2r}\ge 3/4$.
The one-coordinate second moment of the likelihood ratio is
$1+2(2\alpha)^2/(1/18)=1+144\alpha^2$. Multiplying over coordinates
and using Cauchy--Schwarz on the event gives
\begin{equation}\label{eq:mass}
           \mathbb P(E)\ge \tfrac14 e^{-144\alpha^2 m}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:matching}]
Set $\alpha=r/(300m)$. If $\ln(8d)>2\alpha^2 r$ we are done
as $d\le M$. Otherwise Lemma~\ref{lem:prod} and \eqref{eq:mass} give
$M 2^{-2\alpha r}\ge \tfrac14 e^{-144\alpha^2 m}$.
Since $144\alpha^2 m\le(\ln2)\alpha r$,
we obtain $\ln(4M)\ge(\ln2)\alpha r\ge 2\alpha^2r$.
In both cases $2\alpha^2r=r^3/(45000m^2)$ gives the claim.
\end{proof}

\section{From circuits to treewidth}\label{sec:reduction}
\subsection{A disjoint cover and a common matching}
Here is a self-contained version of the balanced-rectangle step
\cite{bcms,mvs}. Define the scope of a gate as the set of variables
syntactically reachable below it. A cut is $B$-balanced if each side
contains at least $|B|/3$ members of $B$.

\begin{lemma}\label{lem:cover}
Let $B$ be a set of at least two variables in the output scope.
A d-DNNF of size $s$ admits a disjoint cover of its satisfying
assignments by at most $2s$ rectangles on $B$-balanced cuts.
\end{lemma}

\begin{proof}
First make gates binary by associating their inputs. Disjointness
of scopes or of satisfying sets is preserved. The number of wires
after conversion is at most $2s$ since a gate of fan-in $d\ge2$ uses
$2d-2$ incoming wires after binarization.

On a satisfying input start at the output. While the current scope
contains more than $2|B|/3$ terminals from $B$, take the unique true
child of an OR, or the child with more terminals of an AND, breaking
ties in a fixed way. A leaf cannot have more than $2|B|/3$ terminals.
Group inputs by the last traversed wire $p\to g$, oriented down the
circuit.

The event of following a given prefix through $p$ and taking that wire
is the conjunction of $g$ being true and of all the bypassed AND
siblings being true. At OR gates truth of the selected child implies
truth of the parent and excludes all other choices. AND selections
depend only on scopes. Every bypassed sibling strictly above $p$ is
disjoint from the scope of $p$. Taking the union over possible prefixes
ending in the same wire preserves the common factor at $g$.

If the scope of $g$ contains at least $|B|/3$ terminals, take it as
one side. This handles every AND step, since its heavier child
has more than a third, and its sibling has disjoint scope.
If $g$ has fewer terminals, $p$ is an OR. The variables in the scope
of $p$ outside the scope of $g$ are then free on this event.
Enlarge the side of $g$ using these variables to contain exactly
$\lceil |B|/3\rceil$ terminals. This gives the desired rectangle in
either case. Distinct last wires give disjoint events.
\end{proof}

\begin{lemma}\label{lem:matching}
Suppose $G$ has maximum degree $\Delta\ge1$. Let $B_0=1+2(\Delta-1)
+4(\Delta-1)^2$ and $D_0=B_0^2$. If each of $L$ cuts crosses at least
$b>0$ edges and $L<\exp(b/(8B_0D_0))$, there is one induced matching
crossing each cut in at least $b/(2B_0D_0)$ edges.
\end{lemma}
An induced matching is a set of vertex-disjoint edges such that no
other edge joins any two of their endpoints. One matching must work
simultaneously for all the cuts, since different rectangles can use
different partitions.

\begin{proof}
Use the line graph of $G$. Give every edge an independent continuous
uniform priority. Retain it when it has smallest priority in its closed
radius-two ball. Each such ball has at most $B_0$ members. Two retained
edges are at line-graph distance at least three, so the matching is
induced. Each edge is retained with probability at least $1/B_0$.

For a fixed cut greedily select at least $b/D_0$ crossing edges at
pairwise distance greater than four. Indeed a closed radius-four ball
is covered by at most $B_0$ radius-two balls. Retention indicators
on the selected edges are independent because they use disjoint
priority sets. Their sum has mean at least $b/(B_0D_0)$. A Chernoff
bound gives failure probability at most $\exp(-b/(8B_0D_0))$. The union
bound proves the claim without any dependence on the total number of
edges in this probability estimate.
\end{proof}

\subsection{Terminals from treewidth}\label{sec:term}
\begin{proposition}\label{prop:combined}
Let $B$ be a set of at least two vertices of an $N$-vertex graph of maximum degree
$\Delta$ and suppose every $B$-balanced cut crosses at least $b>0$
edges. A d-DNNF of size $s$ for $F_G$ whose output scope contains
$B$ satisfies
\[
           \logb(2s)=\Omega_\Delta(b^3/N^2).
\]
\end{proposition}

\begin{proof}
Take the cover of Lemma~\ref{lem:cover}, with $L\le2s$ rectangles.
Put $C=B_0^3$ from Lemma~\ref{lem:matching}.
If $L\ge\exp(b/(8C))$ the bound follows from $b\le\Delta N/2$.
Otherwise use Lemma~\ref{lem:matching} to obtain a common induced
matching of $m$ edges, crossing each cut in at least
$r=\lceil b/(2C)\rceil$ edges.
Set every variable off the matching to zero. Since it is induced, the
restricted function is exactly $1-D$ on the matched bits. The rectangles restrict to
rectangles on the remaining variables, and disjointness is preserved.
As $r\ge1$, the restricted function has a satisfying input.
At least one rectangle survives, so its cut can also carry the
constant product in the representation of $D$.
Apply Theorem~\ref{th:matching} with $m\le N/2$ and $M\le2s+1$.
Then $\logb(8M)=O(\logb(2s))$, giving the result.
\end{proof}

A tree decomposition has a bag for each node of a tree, contains both
endpoints of every edge in some bag, and the bags containing each vertex
induce a nonempty connected subtree. Its width is the largest bag size
minus one. Treewidth is the minimum width.

\begin{lemma}\label{lem:terminals}
If $\tw(G)\ge 4k$ for an integer $k\ge1$, some set of $3k+1$
nonisolated vertices has the property that every cut balancing this
set to within one third cuts at least $k+1$ edges.
\end{lemma}

\begin{proof}
Delete isolated vertices, which does not change positive treewidth.
Suppose for every set $B$ of $3k+1$
vertices there is a cut balancing $B$ with at most $k$ crossing edges.
Choosing one endpoint per crossing edge gives a set $Z$ of size at
most $k$ such that every component after removing $Z$ contains
at most $2k$ members of $B$. This property passes to induced
subgraphs by intersecting $Z$ with the subgraph.

Induct on the order of an induced subgraph $H$, with a designated set
$X$ of at most $3k$ vertices. We construct a tree decomposition with
a bag containing $X$ and bag size at most $4k$. If $|V(H)|\le 4k$,
one bag suffices. Otherwise extend $X$ to a set $B$ of size $3k+1$.
Use the separator $Z$ in $H$. For each component $A$ of $H-Z$
recurse on $H[A\cup Z]$ with designated set
$(B\cap A)\cup Z$, of size at most $3k$. The child graph is smaller,
since $A\cup Z$ contains at most $3k$ members of $B$.
Join its designated bag to the central bag $X\cup Z$.
The intersections with the central bag are contained in the
designated bags. Edges are covered and vertex occurrences stay
connected. This gives width at most $4k-1$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:low}]
For $w<4$ the bound follows from $\logb(2s(G))\ge1$.
For $w\ge4$ use Lemma~\ref{lem:terminals} with $k=\lfloor w/4\rfloor$ and apply
Proposition~\ref{prop:combined} with $b=k+1$. Every nonisolated
vertex is essential, as witnessed by setting just one of its neighbors
to one and all remaining vertices except itself to zero. Hence the
output scope contains the terminals and $b=\lfloor w/4\rfloor+1>w/4$.
\end{proof}

\subsection{An application to query lineages}\label{sec:lineage}

A query lineage records which choices of input tuples make a query true.
For $k\ge1$, let $H_k(m)$ be the lineage of the query $h_k$ of
Beame, Li, Roy and Suciu \cite[Section 3.2]{blrs17} on the complete
instance over a domain of size $m$. Each possible tuple of each
relation has its own variable. The unary relations $R,T$ give
the terminals $R_1,\ldots,R_m$ and $T_1,\ldots,T_m$ of $K_{m,m}$.
Replace each edge $R_iT_j$ by a path whose internal vertices
$S^1_{ij},\ldots,S^k_{ij}$ correspond to the tuple $(i,j)$ in the
$k$ binary relations, in order. Then $H_k(m)$ is the graph 2-DNF
of this subdivision. In particular,
\[
   H_1(m)=\bigvee_{i,j=1}^m
   \bigl((R_i\wedge S^1_{ij})\vee(S^1_{ij}\wedge T_j)\bigr).
\]
The graph has $N=km^2+2m$ vertices and maximum degree $m$ for
$m\ge2$. We apply Theorem~\ref{th:low} after retaining a sparse
set of paths.

\begin{corollary}\label{cor:hk}
For every fixed $k\ge1$, the minimum d-DNNF size $s_k(m)$ of $H_k(m)$
is $2^{\Theta(m)}$, equivalently $2^{\Theta(\sqrt N)}$ in the number
of variables. For arbitrary $k\ge1$, the following bounds hold
with absolute implied constants.
\[
   \logb(2s_k(m))=\Omega\bigl(m/(k+1)^2\bigr),\qquad
   s_k(m)=O\bigl(km^2\,2^m\bigr).
\]
\end{corollary}

\begin{proof}
For sufficiently large $m$, take the graph $J$ from
Lemma~\ref{lem:hosts} on $b=\lfloor m/2\rfloor$ vertices.
Assign its vertices to distinct rows and its edges to distinct
columns. There are enough columns since $e=|E(J)|\le 3b/2\le m$.
Keep all assigned terminals. Keep the internal vertices of path
$(i,j)$ precisely when vertex $i$ is incident with edge $j$ in $J$.
Set all unused terminals and all other internal vertices to zero.

Each edge $j$ of $J$ with endpoints $i,i'$ now gives a path of
length $2(k+1)$ through $T_j$. For $k=1$ the path is
$R_i,S^1_{ij},T_j,S^1_{i'j},R_{i'}$. These paths have disjoint
interiors. The remaining graph has $b+(2k+1)e=O((k+1)m)$ vertices,
maximum degree at most three and treewidth $\Omega(m)$, since it
contains $J$ as a minor. Theorem~\ref{th:low} gives the claimed lower
bound. Fixing variables to constants preserves decomposability and
determinism and cannot increase size.

An OBDD first stores the $m$ row bits. For $j=1,\ldots,m$ it reads
$T_j$ and scans column $j$ in increasing order of $i$. It checks
each path from the stored $R_i$ through $S^1_{ij},\ldots,S^k_{ij}$
to the stored $T_j$, accepting at the first violated edge and
rejecting if none occurs. Only $T_j$ and the preceding bit are
needed beyond the row bits. Thus $km^2+2m$ layers of width $O(2^m)$
give size $O(km^2\,2^m)$.
\end{proof}

Beame et al.\ \cite[Theorem 3.6]{blrs17} proved exponential FBDD
lower bounds for this family. Beame and Liew
\cite[Theorem 4.3]{bl} treated $H_1$ for sentential decision diagrams.
For deterministic structured circuits, the corresponding fixed-$k$
lower bound also follows from Bova and Szeider \cite[Lemma 8]{bs}.
Indeed, setting every layer except two consecutive layers to zero
isolates the disjunction for that pair, always with the same variable
tree. Corollary~\ref{cor:hk} requires no such tree.

In this notation $H_0$ is defined separately as
$\bigvee_{i,j}(R_i\wedge S_{ij}\wedge T_j)$.
Mengel and Vinall-Smeeth \cite[Theorems 3.1 and 7.1]{mvs} prove a
d-DNNF lower bound for $H_0$ and extend it to nonhierarchical
self-join-free conjunctive queries. For $k\ge1$, the query giving
$H_k$ is a union of conjunctive queries, one for each pair of
consecutive layers.

\section{An integer sum with two reading orders}\label{sec:sum}

We turn to Theorem~\ref{th:upper}. Its proof is independent of
the lower bound. We will first represent the cleanliness of the
middle edges by a sum of integers whose signs may vary. Each
summand must admit a reading order that will later be compatible
with the remaining edges of the graph.

\paragraph{Quantifiers.}
Fix an arbitrary integer $r\ge2$ for the upper bound. Our aim is a
cost of $Cv/r+O_r(\log v)$ bits for an absolute $C$, allowing also
$o(v)$ preliminary bits at each fixed $r$. We will bound the
limsup of the normalized log size for every fixed $r$, then let
$r\to\infty$. The constants depending on $r$ can be very large.

Let $k$ be a multiple of $r$. Consider $s$ copies of the following
pattern. There are $k$ clusters, and $P$ matching slots between
every unordered pair of clusters. Each slot carries two input bits,
one at each end. Let $n=k(k-1)Ps$ count all endpoint bits $u$.
Write $D(u)$ for the indicator that all slots are clean.
An integer sum tree has each vertex labeled by an integer function
of $u$, the sum of its children's functions at internal vertices.
We allow unary and binary branching. A name is a binary identifier
independent of the input.

\begin{lemma}\label{lem:tree}
There exist constants $k,P$ depending only on $r$ such that
for all large $s$ there is an integer sum tree with root $D$
with the following properties.
\begin{enumerate}
\item All vertices have distinct names of length $B\le C n/r$ for an absolute $C$.
The absolute values of all vertex weights are below $2^L$ for some $L=O_r(n)$.
\item The functions at any fixed constant number of specified
vertices are determined by the final state of a single scan in
copy order with $O_r(\log n)$ bits of memory.
\item At a specified leaf there is also a scan in an order
of $r$ equal groups of clusters, keeping $n/r$ bits for the
current group plus $O_r(\log n)$ bits.
\end{enumerate}
\end{lemma}

\begin{proof}
The crossing method and its application to a complete graph follow
Zhou \cite[Lemma 6.6 and Theorem 6.7]{zhou}. For the exterior
algebra identity and the resulting integral decompositions see
Khoruzhii \cite[Sections 3--4, Lemma 1]{kho}. The three-bit
eight-square construction in \cite[Section 2.4, equation (12)]{ant}
writes twice the crossing as a sum. See also Majdoddin
\cite[equation (3) and Theorem 2.7]{maj} for the exponent $23/6$.
We use an elementary integral realization with coefficient one.
Integral decompositions are already known. The features needed here
are a common grouping across copies, a short description of each
branch, and recovery of integer values in the two stated orders.

\paragraph{A crossing.}
For corners $\begin{smallmatrix}x&y\\u&z\end{smallmatrix}$
with $p$-bit labels, we need the array
$[x=z][y=u]$. A row factorization of width $a$ means
a sum of $2^a$ products of integer functions of $(x,y)$ and
$(u,z)$. Column factorization uses $(x,u)$ and $(y,z)$.
Brackets denote indicators. Padding by zero terms is allowed.

First let $p=3$. Use the free abelian group on subsets of
$[4]$. Let $C_i$ insert $i$ and $A_i$ delete it, giving zero
when impossible. In both operations use sign $(-1)^j$, where
$j$ counts smaller elements present. Let
$(G_1,\ldots,G_8)=(C_1,\ldots,C_4,A_1,\ldots,A_4)$, and
let $H_1,\ldots,H_8$ be the list with insertions and deletions
interchanged. Then
\[
       G_xH_z+H_zG_x=[x=z]I .
\]
For $x=z$ just one order restores the input. Two identical
operations square to zero. On different elements reversing
the order toggles exactly one sign when both operations are possible.
Index even subsets by $y,u\in[8]$. Reading matrix entry $(u,y)$
gives the crossing as two pieces. The term $H_zG_x$ factors
across rows through eight odd subsets, and $G_xH_z$ across
columns. The other direction always has the trivial width six
by listing all rows or columns of the flattening.

For $p=3h$ use $h$ copies of this identity, grouping the $2^h$
words into two pieces by majority type with fixed tie breaking.
On the majority cut the factorization length of a piece is at
most $2^h8^{h/2}64^{h/2}=2^{11p/6}$. On the other cut use
the trivial width $2p$. For general $p$ pad by up to two bits
with zeros. Using the trivial bound if necessary, choose positive
integer widths whose sum is at most $23p/6+6$, each at most
$2p$. Indeed the improved width is at most
$\lceil 11\lceil p/3\rceil/2\rceil$, which is at most $11p/6+6$.
In particular the sum is at most $3.86p$ for $p\ge300$.

\paragraph{Contraction.}
A copy at order $q$ is a complete graph on $q$ sites, each
representing the same number of original clusters. The grouping
is common to all copies. In copy $\nu$ each pair of sites has
a wire of width $p_\nu$, a shared index of that many bits.
The value is the sum over wire indices of the product of site
tables. Each table uses only its incident indices and its own
input bits. Initially $q=k$, $p_\nu=P$. A slot with bits $x,y$
uses one wire bit $a$ with local factors $[a=x]$ and $1-ay$.
Multiply local factors at each site. Thus the product of
the copy values is $D$.

Suppose $q=g^2$ and place sites in a $g$ by $g$ square.
Set $T_\nu=q^2p_\nu$ and $T=\sum_\nu T_\nu$.
Make a separate $p_\nu$-bit index at each end of a wire and
enforce equality of these two indices. In every rectangle of two rows
and two columns apply the crossing identity to the two diagonal
equalities. Each nonstraight wire occurs once. Branch on
one of two pieces per crossing and copy.

After these choices merge sites by rows or by columns, with
one orientation for all copies. For rows, insert the row
factorizations and sum the old half-indices within each row,
including the straight wires internal to it. Between two
rows concatenate the $g$ straight indices and the new indices
from $\binom g2$ crossings. Their total width is at most
$g^2p_\nu$. The column case is symmetric. Either rewrite
preserves the value on that branch within each copy.

Use the resulting widths as weights on the resulting graph on $g$ sites.
Write $U_\nu$ for the sum of weighted degrees.
Choose the orientation minimizing $\sum_\nu U_\nu$.
For each crossing, averaging the two orientations cancels the
factor two from counting both ends. The straight indices contribute
$g^2(g-1)p_\nu\le T_\nu/g$ in either orientation. As $\binom g2^2\le q^2/4$,
for $g\ge 1000$ and all $p_\nu\ge300$ this gives
\[
           \sum_\nu U_\nu
             \le (3.86/4+1/g)T\le .966T .
\]

\paragraph{Equalizing widths.}
For a desired next order $Q$ take $g$ a sufficiently large
multiple of $Q$. Partition the $g$ sites uniformly into $Q$
equal parts, identically in all copies. For copy $\nu$ let
$Z_{ij}$ be the total weight between parts $i,j$, $i\ne j$.
Then
\[
  \mathbb EZ_{ij}=\frac{g}{g-1}\frac{U_\nu}{Q^2},
     \qquad
  \operatorname{Var} Z_{ij}\le 4T_\nu^2/g .
\]
Indeed each ordered pair of sites is equally likely in any
two specified distinct slots of a random permutation. Swapping
two sites changes $Z_{ij}$ by at most $2g^3p_\nu=2T_\nu/g$.
Reveal the permutation successively. Conditional means for two
possible next choices differ by at most this bound by coupling
the completions by a swap. The increments of successive conditional
means have conditional mean zero, so their cross terms average
to zero. Summing the $g$ squared bounds proves the variance claim.

Write $Z_\nu=\max_{i\ne j}Z_{ij}$. By bounding the maximum
deviation by the sum of absolute deviations, for large enough
$g$ depending only on $Q$,
\[
   \mathbb E[Q^2 Z_\nu]\le
   \frac{g}{g-1}U_\nu+2Q^4T_\nu/\sqrt g\le U_\nu+.01T_\nu .
\]
Here $U_\nu\le T_\nu$ by the pair bound.
Fix a common partition minimizing $\sum_\nu Z_\nu$.
Merge each part, summing internal indices. Concatenate indices
for each pair of parts and pad to width $Z_\nu$ by zero extension
of the tables. Straight indices and the pair bound give
$p_\nu\le Z_\nu\le(g/Q)^2g^2p_\nu$, hence $Q^2Z_\nu\le T_\nu$.
The new total $T$ is at most $.98$ times the old one.
All partition and tie choices use only the branch, never the input.

\paragraph{The tree.}
Choose $d$ with $.98^d\le 1/r$. Starting at final order $r$,
choose the $d$ preceding orders backwards by the rule
$q=g^2$ just proved. The initial order is $k$, divisible by $r$.
Set $P\ge \max(300,dr)$ an integer. The initial $T$ is at most
$2n$. The crossing choices over all stages use at most
$dk^2s\le2n/r$ bits. At final order $r$, branch on the values
of all remaining indices. This costs at most half the final
$T$, hence at most $n/r$ bits.

\paragraph{Invariant for the sum tree.}
Order the crossings and the final index bits deterministically at
each stage. A node $a$ specifies a prefix of binary choices. Perform
all deterministic rewrites up to the next choice or termination.
Let $f_{a,\nu}(u_\nu)$ be the current contraction of copy $\nu$,
where $u_\nu$ denotes its input bits. A contraction sums the product
of its factors over all still free indices of that copy. Unchosen
crossings retain their two original equalities. Put
\[
             z_a(u)=\prod_{\nu=1}^s f_{a,\nu}(u_\nu).
\]
We show that this product is the sum of the weights at all leaves
below $a$, with each leaf counted once.

First, the deterministic rewrites preserve the current contraction
of each copy separately. Splitting a wire and imposing equality
gives exactly one consistent pair of half-indices for each old
index. Once all crossing pieces at this stage have been chosen,
fix the common orientation using their factorization widths.
Insert each selected piece's factorization in that orientation,
with a distinct bridge index for each crossing. Summing this index
recovers the piece for every fixed choice of the old half-indices.
For each straight wire use its equality constraint to identify the
two half-indices before grouping the factors by row or column.

For a merger by rows, fix the indices between rows, including the
bridges. Let $I_R$ be all indices internal to row $R$ and $P_R$
the product of the factors assigned to it, with the fixed indices
suppressed. Every remaining factor belongs to one row, since each
half of an inserted row factorization uses only the old half-indices
in that row. The sets $I_R$ are disjoint, so
\[
          \sum_{(I_R)_R}\prod_R P_R(I_R)
                  =\prod_R\left(\sum_{I_R}P_R(I_R)\right).
\]
Here the sums range over assignments to the indicated index sets.
This defines the merged site tables without changing the value.
The argument applies to columns as well. The same calculation with
parts in place of rows proves invariance under the equalizing
merger. Concatenation is a bijection on tuples of indices. When
padding a wire, extend each incident table by zero off the slice
where the new bits are zero. Only one extension of each old index
can contribute.

Now let the next choice concern copy $\mu$. Choosing a crossing
piece replaces one factor by the two summands of its identity.
Choosing a final index bit partitions the sum into its zero and
one slices. In either case, after the deterministic rewrites,
\[
 \begin{aligned}
 f_{a,\mu}&=f_{a0,\mu}+f_{a1,\mu},\\
 f_{a,\nu}&=f_{a0,\nu}=f_{a1,\nu} \qquad(\nu\ne\mu).
 \end{aligned}
\]
The two children may choose different common layouts. Each layout
preserves the contraction of every copy on its own branch. Thus
$z_a=z_{a0}+z_{a1}$. Induction from the leaves proves the invariant.
The quantity summed over descendant leaves is the full product
at each leaf. An unchanged factor alone would be counted twice
at a split in another copy.

The initial product is $D$. Since the binary depth is at most
$3n/r$ and deterministic rewrites require no nodes, the tree
has fewer than $2^{3n/r+1}$ vertices, giving the name bound.

\paragraph{Recovering weights in copy order.}
No index is ever shared across copies. All common layout choices
are functions of the prefix, so fixing a node fixes the layout
used to compute its individual factors.

At each completed stage $q^2p_\nu\le k^2P$. Fix a factorization for
each possible width, piece and direction. In one copy the number of
stages, sites, indices, partial choices and input bits are all
bounded in terms of $r$ alone. The values of $f_{a,\nu}$ belong
to a single finite set $\mathcal F_r\subset\mathbb Z$, independent of
$s$. Bounding the product by
$(1+\max_{t\in\mathcal F_r}|t|)^s$ gives a positive integer
$L=O_r(n)$ as required.

For $c_0$ vertices specified before the scan, keep a buffer for
one copy and a histogram of factor values for each vertex. This
uses at most
\[
 k(k-1)P+c_0|\mathcal F_r|\lceil\logb(s+1)\rceil
       =O_{r,c_0}(\log n)
\]
bits. The histograms determine each product, including signs and
zeros. The copy number and the chosen vertices are fixed at each
position of the diagram. A final Boolean test on these products
can be hardwired for each state. There is no need to store the
integer products in binary.

\paragraph{Recovering a leaf in cluster order.}
At a specified leaf $f$ all remaining indices are fixed. Every
final site uses only the inputs from the clusters merged into it.
The grouping into $r$ sets $C_j$ of $k/r$ clusters is common to
all copies. Thus
\[
       z_f(u)=\prod_{j=1}^r\prod_{\nu=1}^s
                      g_{f,j,\nu}(u_{\nu,C_j}).
\]
Buffer the $(k/r)(k-1)Ps=n/r$ bits of one group. Update a histogram
of the site entries for that group, retaining the counts from
earlier groups. These entries also range over a fixed finite set
and each counter is at most $rs$. This gives the second order with
$n/r+O_r(\log n)$ bits. The group buffer remains available until
the next group starts.
\end{proof}

\section{An array for transporting integer weights}\label{sec:array}

The integer carried by an edge of the sum tree can be exponentially
large. We encode it by a function on auxiliary words. The function
has its original value at the zero array and bounded magnitude
everywhere else. At the zero array, conservation at each internal
vertex will cancel the large terms. For now the auxiliary bits are
independent formal variables. Section~\ref{sec:scans} will substitute
actual tests on the paths.

Let $s$ be divisible by $r$. Group the $n$ positions by cluster
and by batch of $s/r$ consecutive copies. There are $K=kr$
groups, each of size $n/K$. Use $K$ words $X_j$ of length
$m=1+B+L+1$. The first bit is a flag, the next $B$ a name
and the rest an $(L+1)$-bit tail. Write $X$ for their array.

At each word choose a prescribed name. The profile of names
is denoted $\lambda$ and may be constant. The following masks
are indicators, where a star denotes a free bit.
\[
  E_i=[\,1,\ \text{prescribed name},\ 0^{L-i+1}1*^{i-1}\,],
   \qquad 1\le i\le L+1.
\]
Let $\delta$ indicate the all-zero word. Put
\[
   V_0=\delta-E_1,\qquad V_i=2E_i-E_{i+1}\quad(1\le i\le L).
\]
Then $\sum_{i=0}^L2^{-i}V_i=\delta-2^{-L}E_{L+1}$
and $\sum_i|V_i|\le3$. For an integer $|z|<2^L$ use
$\tau_j(z)=\operatorname{trunc}(2^{-j}z)$ towards zero. Set
\[
    T_z^\lambda(X)=
       \sum_{I\in\{0,\ldots,L\}^K}
       \tau_{|I|}(z)\prod_{j=1}^K V_{I_j}(X_j),
    \qquad |I|=\sum_j I_j .
\]
We have $T_z^\lambda(0)=z$ and $|T_z^\lambda(X)|\le 2\cdot3^K$
elsewhere. Indeed truncation costs at most $3^K$ pointwise, and
off zero the untruncated sum has magnitude at most $|z|2^{-L}$.
A nonzero value requires every nonzero word to be a valid
$E_i$ with its prescribed name.

\paragraph{Four contributions.}
Use the tree of Lemma~\ref{lem:tree} with an extra edge entering the root $o$ of
weight $D$. Every other edge carries the value of its child.
At an internal vertex $a$ the incoming weight equals the sum
of outgoing weights. Write $I_a$ for its incidences and
$\epsilon_{ae}=+1$ for incoming, $-1$ for outgoing.
Use superscript $a$ for the constant name profile of $a$.
Let $z_e$ denote the weight of $e$ and $e_f$ the edge entering
a leaf $f$. Then
\begin{align}
  D[X=0]={}&T_D^o+
  \sum_{e=(a,b)}(T_{z_e}^b-T_{z_e}^a) \label{eq:list}\\
   &-\sum_{a\ {\rm internal}}\sum_{e\in I_a}
                \epsilon_{ae}T_{z_e}^a
    -[X\ne0]\sum_{f\ {\rm leaf}} T_{z_{e_f}}^f .\notag
\end{align}
The edge sum omits the extra edge. A vertex at the head of an
ordinary edge contributes with a plus sign in the edge sum, and its
parent with a minus sign. Thus the internal incidence sum cancels
all internal terms, including the root contribution from the extra
edge. What remains is $[X=0]\sum_f T_{z_{e_f}}^f$, equal to the
left side.
The last term can use the special leaf order. For $X\ne0$
at most one leaf contributes, identified by any nonzero word.

Expand the other three terms into products. The root term is
$D\prod V_0$. At an internal vertex combine the coefficient
for a given $I$ before expansion. It is
$-\sum_{e\in I_a}\epsilon_{ae}\tau_{|I|}(z_e)$, of magnitude
at most three by conservation. It vanishes for $I=0$.

For an edge change the prescribed names from parent $a$ to child $b$ one
word at a time in increasing order and telescope. At step $t$,
words before $t$ use $b$, words after $t$ use $a$.
Fix the indices in the other words with sum $j$. Their factors
multiply the following expression on word $t$.
\[
       \sum_{i=1}^L
       (2\tau_{j+i}(z_e)-\tau_{j+i-1}(z_e))
                       (E_i^b-E_i^a).
\]
Indeed the $\delta$ term cancels, consecutive masks collect
as displayed and $\tau_{j+L}(z_e)=0$. Every coefficient has
magnitude at most one. Treat the two names as separate signed
choices. Only word $t$ needs its entire mask tested.

\section{Short labels for signed units}\label{sec:units}

We require two different tests. One test fixes a single product
in advance and must tolerate omitted bits. The other test must
recover every sign on the actual input in order to pair positive
and negative units.

Expand every $V_0$ as consecutive differences of singleton
indicators on a simple cube path from zero to $E_1$. Turn on
the required name bits in order, then the last tail bit, then
the flag \emph{last}. Thus every supported word with flag one
has the prescribed name. Give successive steps alternating
colors, so steps of the same color have disjoint supports.

For $V_i$ with $i>0$, factor out the flag, name, common zero
prefix and common free suffix. On the two remaining bits use
\[
           2[01]-[10]-[11]
          =2([01]-[11])+([11]-[10]).
\]
Call the position of the leftmost tail one, counted from the right,
its height. Use four other colors, recording the parity of $i$ and which
difference is taken. Both steps use only heights $i,i+1$, so
distinct steps of a given color have disjoint supports.
Use one further color for the disjoint masks $E_i$ at
the changed word $t$ of an edge. All assertions of disjointness
within colors refer to a fixed prescribed name.

Replace every nonzero signed contribution, including the direct
leaf value with its minus sign, by that many units in absolute
value with the same sign. The multiplicity of one product, or of the direct leaf term, is bounded by
$2\cdot3^K+3\cdot2^K$. Use a label containing
\begin{itemize}
\item the role in \eqref{eq:list} and, for an edge, $t$,
the choice of old or new, and the index of the child among
the parent's at most two children,
\item a tuple of word colors except in the direct leaf case,
\item a unit number from one through the actual multiplicity.
\end{itemize}
The label pool has size $O_r(1)$ since $K=kr$ depends only on $r$. It excludes the vertex names,
indices $i$ of heights and positions along the paths.
These indices belong to a proposed realization fixed before any
variable is read in Section~\ref{sec:scans}. They determine the
omitted layers even though the label does not record them.

\paragraph{Uniqueness and simultaneous access.}
On any input a label has at most one supported realization.
For an internal vertex at least one word has positive index,
hence flag one, and all words with flag one display its name.
The leaf case was already unique. For a transfer the changed
word $t$ has flag one. If it displays the old name the parent
and child index determine the edge. For the new name the
child alone determines the edge. With the names fixed, colors
determine supported steps or masks uniquely.

Moreover only constantly many tree vertices must be accessed
to compute \emph{all} units. Read the names in the first
and last words with flag one, in a fixed order of the $K$
words, using a failure value for an invalid or absent name.
These include every possible internal or leaf name.
In an edge transfer all flagged words before $t$ show the
child and all after $t$ the parent. Thus one of the two names
is an endpoint of this edge. It suffices to query the weights
on all edges incident to either decoded vertex and the extra
edge. Enumerate candidates without duplication. All names
needed for masks and paths are then known too, including the
root. Lemma~\ref{lem:tree} permits these queries in copy order.

\paragraph{Omissions.}
Let $\beta_\alpha$ be a label's signed unit, zero if absent.
Using Hamming weight define
\[
  \sigma_\alpha=-(-1)^{\wt(X)}\beta_\alpha,\qquad
  \sum_\alpha\sigma_\alpha=-D[X=0].
\]
Indeed the sum of the uncorrected units is $D[X=0]$ by
\eqref{eq:list}, and the multiplier is $-1$ at $X=0$.
The support of a difference step tests all its prescribed bits
except the one that changes. Changing that bit reverses its
sign. The parity therefore makes the compensated unit
$\sigma_\alpha$ independent of that bit on its support.
Consequently any particular expanded product with its compensated
sign is testable omitting one bit per word except possibly
word $t$. This works for simultaneous changes of all omitted
bits. A test for this fixed product must omit the decoder checks.
Other units and the decoded names can change.

\begin{lemma}[Recovering all signs]\label{lem:recon}
Fix in advance two guesses for the first and last flagged names,
respectively. Decode an absent flag sequence or an invalid name as
the single failure value $\bot$. A scan of $X$ in word order can
verify these guesses. For the unique correct guesses, the state of
this scan together with a copy scan of $u$ determines the entire
vector $(\sigma_\alpha)_\alpha$. The total state uses
$O(B)+O_r(\log n)$ bits, with an absolute constant in the first
term.
\end{lemma}

\begin{proof}
A guess is a vertex or $\bot$. Compare the name at the first flag
with the first guess, and retain the result of the comparison at
the most recent flag with the second guess. At a flagged but
invalid name only $\bot$ matches. With no flags require two
failures. Two failures are possible even when flags occur.

For each successful name in the guesses take its incident tree
edges, and include the extra edge entering the root. This gives
at most seven edges. Take the root, the guessed vertices and
their tree neighbors as candidate names, at most nine in total.
All choices are fixed before the scans. A supported internal or
direct leaf term forces its own name to be decoded. In a supported
transfer with the old name at $t$, the last flag gives the parent.
With the new name at $t$, the first flag gives the child. Thus
the edge is among the candidates in either case. For internal
terms enumerate only the successfully decoded vertices. Their
incident weights, and all other required weights, are determined
by the copy scan in Lemma~\ref{lem:tree}. Remove duplicates in
each enumeration.

For a word record the flag, the zero indicator, its parity, and
equality of its name field to each candidate. Define its tail
height to be zero for an all-zero tail and otherwise the position
of the leftmost one, numbered from the right starting at one.
Record this height and the bit immediately to the right of that
one, using zero if absent. For each candidate also record the
vertex index of the word on its simple path for $V_0$, or failure.
The only possible tails on this path are zero and the last-bit
singleton, distinguished by heights zero and one. The buffered
name field, flag and height decide the path index. We can discard
the $B$-bit field after processing this word.

The path index determines both incident differences when present.
An $E_i$ test uses the flag, name agreement and height $i$.
For a positive index $i$ the two differences in the displayed
expansion of $V_i$ have the following values once the common
prefix and name tests succeed.
\[
 \begin{array}{c|rr}
 \text{two bits}&2([01]-[11])&[11]-[10]\\ \hline
 01& 2&0\\
 11&-2&1\\
 10& 0&-1
 \end{array}
\]
Height $i$ gives the first row. Height $i+1$ uses the successor
bit to distinguish the other two. All other heights give zero
for both differences. This distinction is essential because
two different colors may contribute at the same word.

The records therefore determine every supported step for each
candidate. Together with the weights they determine each integer
coefficient, the direct leaf value, valid unit numbers and the
sign after parity correction. In particular a nonzero mask does
not by itself certify a present unit. There are $K=kr$ records
with $O(\log(m+2))$ bits each up to an absolute factor, and
$m=O_r(n)$. Only a constant number of full name fields is ever
needed. The vector is a function of the final state. A diagram
can hardwire any Boolean predicate of it at that state.
\end{proof}

\section{From signs to a disjoint partition}\label{sec:partition}

Use a new word $W_j$ at each of the $K$ groups. Its length
$m'=O_r(1)$ is twice the size of the label pool, one position
for every label with either sign. Denote the one-hot word for
a signed label by its symbol. Use one more bit $c$.

For fixed $u,X$, use the compensated signs $\sigma_\alpha$ and pair negative and positive labels by their
ranks in a fixed ordering. One negative remains precisely
when $D=1$ and $X=0$. We partition all $W,c$ into accepting
cases except for the point $W=0,c=0$ in that event.

\begin{lemma}[Marker partition]\label{lem:partition}
For each $u,X$, the cases below partition all $(W,c)$ except
$(0,0)$ when $D(u)=1$ and $X=0$. Each case either tests a single
signed unit, can omit one marker bit in all but at most one group,
or ignores $c$. The latter two types can use the full sign vector.
\end{lemma}

\begin{proof}
\emph{Reservations.}
For each present signed label reserve all nonempty arrays
using only its symbol and zero, on $c=0$ for negative labels
and $c=1$ for positive labels. A reservation tests just that
label with its sign.

\paragraph{Pairs.}
For each pair start with the negative symbol allowed at every
position and replace it by the positive symbol in coordinate
order. At replacement $j$ take two cases.
\begin{itemize}
\item on $c=1$ require the negative symbol at $j$,
\item on $c=0$ require the positive symbol at $j$.
\end{itemize}
In both cases allow independently zero or the positive symbol
before $j$, and zero or the negative symbol after $j$.
Each such free position omits exactly the bit of its allowed
symbol, testing all other bits for zero.

These cases and the reservations cover both layers exactly
once for every nonempty array of the pair with all positive
symbols preceding all negative ones, ignoring zeros.
Indeed, for $c=1$ the first negative is the unique pivot
unless the array is all positive on its support and reserved.
For $c=0$ use the last positive or the negative reservation.
Different pairs use disjoint nonempty arrays since any symbol
determines its signed label and hence its partner.

\paragraph{Exceptional and default cases.}
For a leftover negative take on $c=1$ the whole product
allowing zero or its symbol everywhere. Its reservation covers
the nonzero part for $c=0$. This leaves just the claimed
exception. For every $W$ outside the projections of the pairs
and the leftover case (including their reservations), accept
independently of $c$. This default includes malformed words.
It covers $W=0$ exactly when there is no leftover.

\end{proof}

\paragraph{Example of a changing partner.}
Use the two-leaf tree with $D=1=3+(-2)$ and names
$00,01,10$ for the root and its two children. Take $K=L=2$
and $B=2$ for this abstract example. Use the words
\[
           X_1=1\,01\,001,\qquad X_2=0\,00\,000 .
\]
Then $T_3^{01}(X)=2\tau_1(3)-3=-1$.
After the minus sign in \eqref{eq:list} the direct leaf unit
is positive. The transfer to that child at $t=1$ contributes
a negative unit with coefficient $2\tau_1(3)-3$. It uses the
first $V_0$ step of name $00$ at the second word.
These two units are the only ones present. The flagged first
word rules out the root and second child, and the second word
cannot be a changed word. The parity multiplier is $+1$ because $\wt(X)=3$.
Flip the last bit of $X_2$,
the bit omitted by this step. The negative unit remains negative
after parity correction. The direct leaf unit disappears since
a nonzero word now has flag zero. As the total is still zero,
the negative unit has a different partner. Its own reservation
remains valid.

\section{Reading the subdivision}\label{sec:scans}

We now realize each formal bit by a test on edges of the subdivision.
Omitting one such test separates the vertices of each affected arm into
two intervals. We can then read one interval in cluster order and the
other in copy order. The position of the omitted test is fixed for
each diagram before it reads any input.

\begin{lemma}\label{lem:layout}
Let $H$ range over simple subcubic hosts on $v\to\infty$ vertices.
Replace each edge by a path of positive integral length with fresh,
pairwise disjoint interiors, obtaining $G$ on $N=v^{O(1)}$ vertices.
For each fixed integer $r\ge2$ let $k=k(r)$ be as in
Lemma~\ref{lem:tree}. Suppose that for all sufficiently large $v$
the vertices of $H$ can be assigned to $k$ possibly empty clusters
of size at most $2v/k$ with the following properties.
\begin{enumerate}
\item A subset of the edges between clusters is designated. Each has
length at least $\lceil v\ln v\rceil$, and each unordered pair of
clusters has at most $6v/k^2$ designated edges.
\item Every other edge is internal to a cluster or has length one
and both ends in a set $S\subseteq V(H)$ with $|S|=o(v)$ at fixed $r$.
\end{enumerate}
Then $F_G$ is a disjoint OR of OBDDs of total size $2^{o(v)}$.
The diagrams may use different orders.
\end{lemma}

\begin{proof}
Fix $r$ and a layout as in the lemma. Use the slot multiplicity $P$
of Lemma~\ref{lem:tree} and take
\[
 s=r\left\lceil\frac{6v}{rPk^2}\right\rceil,\qquad
 n=k(k-1)Ps.
\]
Here $s$ counts copies. For large $v$ we have $v\le n\le7v$, and
each cluster pair has $Ps\ge6v/k^2$ slots. Assign each designated
edge a distinct slot for its pair. The two bits of a used slot
are the vertex bits of a middle edge of the replacement path, one
on each side. All unused slots have two constant zeros. This gives
the input $u$ to the sum tree, with $D(u)=1$ precisely when all
the selected middle edges are clean.

\paragraph{Arms and local paths.}
Divide the copies into $r$ batches of $s/r$ consecutive copies.
The positions of $u$ in one cluster and one batch form a group.
There are $K=kr$ groups of $n/K$ positions each. Order the groups
first by cluster and then by batch, and use this order for the words
in the partition of Lemma~\ref{lem:partition}.

On each side of a middle edge take an arm of $p=1+m'+m$ edges
running towards the corresponding original vertex. Number its
vertices $0,\ldots,p$ starting at the middle endpoint. The two
outer endpoints, numbered $p$, must lie strictly inside the
replacement path. Including a spare edge at each end requires
\[
                    2p+3=5+2m'+2m
\]
edges. This is $O_r(v)$ since $m=1+B+L+1$, $L=O_r(n)$ and
$m'=O_r(1)$. Thus the designated paths suffice for large $v$.
Fix these choices once for all diagrams.

An arm belongs to the group of its middle endpoint. In group $g$
write $V(g,i)$ for the row of vertices numbered $i$, in a fixed
slot order. Padding contributes no vertices. Layer $i$ consists
of the edges joining corresponding entries of rows $i-1$ and $i$.
Take the OR of the violations in each layer, with an empty OR
equal to zero. Layer one contributes to a single bit $c$ by taking
the OR over all groups. The next $m'$ layers give the bits of
$W_g$ in order and the last $m$ give those of $X_g$.

The two end segments beyond the arms are local to their respective
clusters. Entire replacement paths within a cluster are also local.
The remaining edges, of length one between clusters with both ends
in $S$, are tested from the initial buffer. Count these edges as
local as well.
Let $E_{\rm loc}$ be the local edges, $E_{\rm mid}$ the chosen
middle edges, and $E_{g,i}$ the edges of layer $i$ in group $g$.
We have a disjoint union
\[
 E(G)= E_{\rm loc}\ \dot\cup\ E_{\rm mid}\
       \dot\cup\ \biguplus_{g=1}^{K}
                    \biguplus_{i=1}^{p} E_{g,i}.
\]
Indeed a designated path of length $d$ consists, in order, of
an end segment, one arm, the middle edge, the other arm and
a second end segment. Thus
$d=d_{\rm left}+p+1+p+d_{\rm right}$, where both end lengths
are at least one and need not be equal. Every other path is
entirely local. The row-$p$ vertex of each arm is shared with its
local end segment. Its bit is read once and stored for reuse.
If $A$ records whether any local edge is violated, the disjoint
edge classes give
\[
       F_G=0\quad\Longleftrightarrow\quad
       A=0,\quad D(u)=1,\quad X=W=0,\quad c=0 .
\]
Substituting these tests into the formal partition is valid even
when two different edges use the same vertex bit.

\paragraph{The local test.}
Every diagram reads $S$ first, stores its values and tests the
local edges between clusters. In a cluster keep all its original
vertices and the outer endpoints on its side of designated paths.
At most $2v/k$ original vertices and $6v/k$ outer endpoints are
needed by the degree bound. Reuse the values already read in $S$.
With both ends available, scan the strict interiors of the local
paths one path at a time, retaining the preceding bit. For a path
of length one the two stored bits suffice. Update $A$ by a single
state bit throughout.

One diagram reads the original vertices and outer endpoints of
each cluster followed by its local interiors, and accepts exactly
when $A=1$. It can ignore all unused variables. All other diagrams
require $A=0$ and obtain the outer endpoints during their arm scans.

\paragraph{Orders for the copy scan.}
An expanded reservation, a pair, the unmatched negative case and
the default case each specify a cut layer $j_g\in\{1,\ldots,p\}$
in every group except possibly one. Call a group with no cut
\emph{uncut}. After the initial read of $S$ use the following order.
\begin{enumerate}
\item Read and store $V(g,0)$ for the uncut group, if any.
\item Process the groups in word order. In a cut group read rows
$j_g,j_g+1,\ldots,p$. In an uncut group read rows $1,\ldots,p$,
using the stored row zero for the first layer. Save the outer
endpoints as row $p$ is read. After the last group of a cluster,
read its original vertices outside $S$ and scan its local interiors.
\item Process the batches in copy order. Within each batch visit
the cut groups in cluster order and read rows $0,1,\ldots,j_g-1$.
Collect the $n/r$ middle bits of the batch, including any pre-read
values and padding. Use the completed buffer to update the required
histograms in exact copy order.
\end{enumerate}
The two intervals in a cut group partition its vertices even when
$j_g=1$ or $j_g=p$. Layers above $j_g$ are tested in the second
step and layers below it in the third. The cut layer is never
tested. Two consecutive rows of at most $n/K$ bits suffice to
produce the layer values. Whenever $c$ is required, accumulate
its contributions from both steps in a single flag.
All cuts in $X_g$ are at layers at least $m'+2$, and all cuts
in $W_g$ are at layers at least two. Only the default case cuts
layer one, and that case ignores $c$.

\paragraph{Acceptance tests in these orders.}
All choices below index separate diagrams. Fix a canonical
description of each choice so that the same choice is used only
once.

\emph{Expanded reservation.}
Fix a signed label, including its unit number, and one proposed
realization, specifying the vertex or edge when needed and the
particular steps and masks. Cut each difference word at its
changing bit in $X_g$. Only the changed word of a transfer can
remain uncut. Test the prescribed bits on the two available
portions, and accumulate parity including the free suffixes,
treating every omitted bit as zero. Evaluate each step's sign
at that same completion. Flipping any subset of the omitted
bits preserves support and changes the product sign by exactly
the factor by which it changes the parity sign. Hence the
compensated contribution agrees with the actual one.
The zero completion changes only the omitted formal coordinates of
$X$, keeping $u,W,c$ fixed. It need not be realized by any assignment
to the graph vertices. Invariance of this particular compensated
unit suffices.
Use the specified tree weights from the copy scan to check the
coefficient, multiplicity, sign and unit number. Check the
reservation layer $c$ and require a nonempty marker array using
only zero and this signed symbol. This diagram never tests a
decoder result or the identity of a partner. Either could change
with an omitted bit.

\emph{Pairs and the unmatched negative.}
For a pair fix the two signed labels, pivot and layer. Leave the
pivot group uncut and test its required symbol. In every other
group the allowed marker word is zero or one prescribed one-hot
symbol. Cut at its one-position in $W_g$ and test all other bits
of that word for zero. This decides membership for either value
of the omitted bit. For an unmatched negative with $c=1$ use
this free choice in every group, with its own symbol. In both
cases check $c$ and verify the specified pair or unmatched status
by rank.

\emph{Default.}
Cut every group at layer one. Store all of $W$ and test that it
lies outside the projections of the pairs and the unmatched case,
including their reservations. This test ignores $c$.

In the pair, unmatched and default tests the second step of the
order supplies all of $X$ in word order. Fix both decoder guesses
before the scan and verify them as in Lemma~\ref{lem:recon}.
Keep only the current $B$-bit name field and the summaries for
the candidate names, computing tail data as the bits arrive.
The verified state and copy histograms determine the signs and
pairing needed by the test. Each input has exactly one correct
pair of decoder guesses, including the canonical failure outcomes.

\paragraph{Direct leaf reservations.}
Fix the leaf and its proposed signed unit. After reading $S$ use
the leaf order of Lemma~\ref{lem:tree}. For each of its $r$ final
groups of clusters, first read all middle rows of those clusters.
Use these $n/r$ bits, including padding, to update the leaf
histogram. Retain the buffer while processing the clusters of
this final group one at a time. In each cluster read rows
$1,\ldots,p$ of each arm group outwards, using the buffered
row zero. Save row $p$ and perform the same local tests as in
step two above. Release the middle buffer only after the last
cluster of the final group.

There are no cuts in this order. Check $c$ and the nonempty
reservation on $W$. Require $X\ne0$ and a valid mask for the
specified leaf at every nonzero word. The mask heights, zero
indicators, total parity and leaf histogram determine the
compensated direct term, including its minus sign. Verify its
actual sign and unit number. Thus mask validity alone never
suffices for acceptance.

Here is a summary of the orders on inputs with $A=0$. Each
omission applies to every group except the indicated uncut ones.
The local test is common to all these diagrams.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\hline
\textbf{Case} & \textbf{Omitted layer} & \textbf{Uncut groups} & \textbf{Weight test}\\
\hline
Expanded unit & Step bit in $X_g$ & Only $t$ if a transfer & Specified term\\
Paired labels & Symbol bit in $W_g$ & Pivot & All signs\\
Unmatched label & Symbol bit in $W_g$ & None & All signs\\
Default & First layer ($c$) & None & All signs\\
Direct leaf & None & All & Specified leaf\\
\hline
\end{tabular*}
\end{center}

\paragraph{Disjointness and cost.}
The local diagram handles exactly the inputs excluded by the
local cleanliness tests. On the remaining inputs each diagram
tests its piece of Lemma~\ref{lem:partition}. A present reserved
unit has a unique supported realization. The pairing and marker
conditions uniquely determine the applicable pivot and layer
in a pair case, and the verified decoder guesses are unique
where used. Consequently the diagrams are disjoint and their
union computes $F_G$.

Each diagram uses at most
\[
       |S|+O(B+n/r+v/k)+O_r(\log v)
\]
bits of state, with absolute constants in the first $O$ term.
Indeed $K=kr$ is fixed for fixed $r$, so the marker array costs
$O_r(1)$ bits and the per-word counters cost $O_r(\log v)$ bits
in total. Only a constant number of full name fields is needed
at once. The choices use $O(B)+O_r(\log v)$ bits as well, since
the step and mask indices have $O_r(v)$ possible values per word.
The name bound of Lemma~\ref{lem:tree}, $k\ge r$ and $n\le7v$
give $O(v/r)$ for all leading terms other than $|S|$.

At any input position $a$ state bits give at most $2^a$ nodes
with two outgoing wires each. Deterministic work between reads,
including updates for empty groups, is part of the transition
function. The final Boolean answer for each state is hardwired,
even when specified using large integer products. Counting all
diagrams and their top OR therefore gives size at most
\[
              O(N)\,2^{C v/r+|S|+O_r(\log v)}
\]
for an absolute $C$. For fixed $r$ the limit superior of the
binary logarithm of the minimum total size divided by $v$ is
at most $C/r$. Letting $r$ tend to infinity proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Fix $r$ and assign each host vertex independently and uniformly
to one of the $k$ clusters. A cluster has expected size $v/k$.
For two distinct clusters the expected number of edges between
them is at most $(3v/2)(2/k^2)=3v/k^2$. Both variances are
$O(v)$. For the edge count this follows because indicators on
vertex-disjoint edges are independent and each edge meets only
a bounded number of others. Chebyshev's inequality and a union
bound over the fixed number of clusters and pairs give a partition
meeting both bounds of Lemma~\ref{lem:layout} for all sufficiently
large $v$. Designate all edges between clusters and take
$S=\emptyset$. The common length $\lceil v\ln v\rceil$ gives
$N=O(v^2\ln v)$, so the lemma applies.
\end{proof}

\section{Two subdivisions of the same host}\label{sec:pair}

We prove Theorem~\ref{th:pair} by moving the long paths between two
halves of a perfect matching. In one assignment the edges that encode
a graph of linear treewidth remain intact. In the other, all short
edges lie within consecutive six-vertex paths or on the cycle that
joins them.

\paragraph{The host.}
Take a simple subcubic graph $J$ on $b$ vertices with
$\tw(J)\ge\alpha b$ as in Lemma~\ref{lem:hosts}. Start with a cycle
on $v=12b$ vertices. Give each vertex $x$ of $J$ a block of twelve
consecutive cycle vertices and denote its first and second six-vertex
paths by $A_x$ and $B_x$. Within each of these paths, number the
vertices from one to six in cycle order and add the matching
\[
                         (1,4),\quad (3,6),\quad (5,2).
\]
In $A_x$ assign a different matching edge to each edge of $J$ incident
to $x$. For each $xy\in E(J)$ remove the two matching edges assigned
to $xy$ and join the odd endpoint of each to the even endpoint of
the other.

The switches use disjoint sets of endpoints and preserve the perfect
matching. All new matching edges join different first paths, which
are separated on the cycle by at least one second path. The original
matching edges have endpoints three positions apart. Thus the matching
is disjoint from the cycle, and the resulting host $H$ is simple,
cubic and Hamiltonian. Since the local numbering agrees in parity
with the cycle numbering, $H$ is bipartite.

Let $U$ be the union of the vertex sets of the $A_x$. Contracting
each $A_x$ in $H[U]$ and discarding loops and duplicate edges gives
$J$. In particular,
\[
             \alpha b\le \tw(H[U])\le \tw(H)\le 12b-1.
\]

\paragraph{Two assignments of lengths.}
Write $M_A$ and $M_B$ for the matching edges with both endpoints
in $U$ and both endpoints outside $U$, respectively. These sets
partition the matching and each has size $3b$. Let $\ell$ be the
smallest odd integer at least $\lceil v\ln v\rceil$. For $G_-$
replace each edge of $M_A$ by a path of $\ell$ edges. For $G_+$
do the same with $M_B$. All replacement paths have fresh, pairwise
disjoint interiors. Both assignments give length $\ell$ to $3b$
edges and length one to the remaining $15b$ edges.
The two sets of long edges have symmetric difference of size $6b$.
Their endpoint sets differ by a rotation through six positions on
the original cycle. Figure~\ref{fig:pair} illustrates the switch.

Both graphs are connected, and odd lengths preserve the bipartition.
Each graph has $12b$ vertices
of degree three and $3b(\ell-1)$ of degree two, giving common order
\[
                  N=12b+3b(\ell-1)=\Theta(v^2\ln v).
\]
Both graphs have treewidth exactly $w=\tw(H)$. Contraction gives the
lower bound. For the upper bound, take an optimal tree decomposition
of $H$. For each replaced edge $xy$ with internal vertices
$z_1,\ldots,z_{\ell-1}$ in order from $x$, attach to a bag containing
$x,y$ a chain of bags
\[
       \{x,y,z_1\},\quad
       \{y,z_i,z_{i+1}\}\quad (1\le i\le\ell-2).
\]
This covers the new edges and preserves connectedness of all bag
occurrences. Since $H$ contains a cycle, its width is at least two.
Consequently $w=\Theta(b)=\Theta(\sqrt{N/\logb N})$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(420,146)%
\small%
\put(81.125,139){\makebox(0,0){$A_x$}}%
\put(172.625,139){\makebox(0,0){$B_x$}}%
\put(264.125,139){\makebox(0,0){$A_y$}}%
\put(355.625,139){\makebox(0,0){$B_y$}}%
\put(12,98){\makebox(0,0){$G_-$}}%
\put(29,98){\makebox(0,0){$\cdots$}}%
\put(409,98){\makebox(0,0){$\cdots$}}%
{\color{ink}\linethickness{0.6pt}\put(43,98){\rule[-0.3pt]{350.75pt}{0.6pt}}}%
{\color{faint}\linethickness{0.55pt}%
\qbezier(134.5,98)(157.375,114)(180.25,98)%
\qbezier(149.75,98)(172.625,72)(195.5,98)%
\qbezier(165,98)(187.875,118)(210.75,98)%
\qbezier(317.5,98)(340.375,114)(363.25,98)%
\qbezier(332.75,98)(355.625,72)(378.5,98)%
\qbezier(348,98)(370.875,118)(393.75,98)%
}%
{\color{mark}\linethickness{1.7pt}%
\qbezier(43,98)(157.375,154)(271.75,98)%
\qbezier(88.75,98)(157.375,130)(226,98)%
\qbezier(58.25,98)(81.125,72)(104,98)%
\qbezier(73.5,98)(96.375,58)(119.25,98)%
\qbezier(241.25,98)(264.125,72)(287,98)%
\qbezier(256.5,98)(279.375,58)(302.25,98)%
}%
{\color{ink}%
\put(43,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(58.25,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(73.5,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(88.75,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(104,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(119.25,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(134.5,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(149.75,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(165,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(180.25,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(195.5,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(210.75,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(226,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(241.25,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(256.5,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(271.75,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(287,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(302.25,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(317.5,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(332.75,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(348,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(363.25,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(378.5,98){\makebox(0,0){\normalsize$\bullet$}}%
\put(393.75,98){\makebox(0,0){\normalsize$\bullet$}}%
}%
\put(12,32){\makebox(0,0){$G_+$}}%
\put(29,32){\makebox(0,0){$\cdots$}}%
\put(409,32){\makebox(0,0){$\cdots$}}%
{\color{ink}\linethickness{0.6pt}\put(43,32){\rule[-0.3pt]{350.75pt}{0.6pt}}}%
{\color{faint}\linethickness{0.55pt}%
\qbezier(43,32)(157.375,88)(271.75,32)%
\qbezier(88.75,32)(157.375,64)(226,32)%
\qbezier(58.25,32)(81.125,6)(104,32)%
\qbezier(73.5,32)(96.375,-8)(119.25,32)%
\qbezier(241.25,32)(264.125,6)(287,32)%
\qbezier(256.5,32)(279.375,-8)(302.25,32)%
}%
{\color{mark}\linethickness{1.7pt}%
\qbezier(134.5,32)(157.375,48)(180.25,32)%
\qbezier(149.75,32)(172.625,6)(195.5,32)%
\qbezier(165,32)(187.875,52)(210.75,32)%
\qbezier(317.5,32)(340.375,48)(363.25,32)%
\qbezier(332.75,32)(355.625,6)(378.5,32)%
\qbezier(348,32)(370.875,52)(393.75,32)%
}%
{\color{ink}%
\put(43,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(58.25,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(73.5,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(88.75,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(104,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(119.25,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(134.5,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(149.75,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(165,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(180.25,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(195.5,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(210.75,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(226,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(241.25,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(256.5,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(271.75,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(287,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(302.25,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(317.5,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(332.75,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(348,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(363.25,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(378.5,32){\makebox(0,0){\normalsize$\bullet$}}%
\put(393.75,32){\makebox(0,0){\normalsize$\bullet$}}%
}%
\end{picture}
\caption{Two consecutive blocks, illustrating one switch for $xy$
using edge $(1,4)$ of each first path. Thick arcs denote paths
of length $\ell$. Thin arcs and horizontal segments have length
one. Other switches are suppressed. In $G_+$ the switched edges
remain short, so restricting to the first paths retains a minor
isomorphic to $J$.}\label{fig:pair}
\end{figure}

\paragraph{The exponential case.}
In $G_+$ the induced graph on $U$ is precisely $H[U]$. Setting all
variables outside $U$ to zero restricts $F_{G_+}$ to $F_{H[U]}$.
Restrictions preserve determinism and decomposability and do not
increase size. Thus Theorem~\ref{th:low} gives
\[
   \logb(2s(G_+))\ \ge\ \logb(2s(H[U]))
       =\Omega\!\left(\frac{(\alpha b)^3}{(6b)^2}\right)
       =\Omega(b).
\]
For the upper bound, an ordered binary decision diagram first reads
and stores the $v$ original bits and checks all edges of length one.
It then reads the interiors of the long paths one at a time in path
order, retaining the preceding bit and a flag for any violation.
Both ends of each path are already available. This gives size
$N2^{O(v)}$ and hence $\logb(2s(G_+))=\Theta(w)$.

\paragraph{The subexponential case.}
We verify the hypotheses of Lemma~\ref{lem:layout} for $G_-$.
Fix $r$ and the corresponding number $k=k(r)$ of clusters. Divide
the cyclic list of $2b$ six-vertex paths, starting at a block
boundary, into consecutive groups of $\lceil\sqrt v\rceil$ paths,
allowing a shorter final group. Each group contains $O(\sqrt v)$
vertices and there are $O(\sqrt v)$ groups. The only short edges
between groups are cycle edges. Put both endpoints of every such
edge in $S$, so $|S|=O(\sqrt v)$.

Assign each group independently and uniformly to one of the $k$
clusters. The number of vertices in a fixed cluster has expectation
$v/k$ and variance at most the sum of the squares of the group
sizes, which is $O(v^{3/2})$. For distinct clusters $i,j$, let
$Y_{ij}$ count the edges of $M_A$ between them. An edge contributes
with probability zero if both endpoints lie in the same group and
with probability $2/k^2$ otherwise. Thus
$\operatorname{E} Y_{ij}\le 2|M_A|/k^2=v/(2k^2)$.
Two edge indicators are independent if their endpoint groups are
disjoint. Each edge shares an endpoint group with only $O(\sqrt v)$
edges of the matching. Summing covariances gives
$\operatorname{Var}Y_{ij}=O(v^{3/2})$.

By Chebyshev's inequality and a union bound, the probability that
some cluster has more than $2v/k$ vertices or some $Y_{ij}$ exceeds
$6v/k^2$ is $O((k^3+k^6)/\sqrt v)$. This tends to zero for the
fixed $r$. Fix a successful assignment and designate the edges of
$M_A$ between different clusters. Each has length at least
$\lceil v\ln v\rceil$. Every remaining edge lies within a cluster
or is a short cycle edge with both endpoints in $S$. The bits of
$S$ can be read once at the start and reused in every cluster order.
Their storage cost is $o(v/r)$ for fixed $r$.

The assignment may depend on $r$, while the graphs $G_-$ are the
same for all $r$. Since $N$ is polynomial in $v$, Lemma~\ref{lem:layout}
gives $\logb(2s(G_-))=o(v)=o(w)$. This proves
Theorem~\ref{th:pair}.

\subsection{Complementation, decisions and variable order}
\label{sec:neg}

For the next statement a DNNF permits arbitrary OR gates and retains
decomposability at AND gates. A decision-DNNF restricts disjunctions
to decisions $(x\wedge f_1)\vee(\neg x\wedge f_0)$ whose continuations
omit $x$. A free binary decision diagram (FBDD) can vary the variable
order from path to path, subject to reading each variable at most once
per path.

\begin{corollary}\label{cor:neg}
Let $G$ be $G_-$ from Theorem~\ref{th:pair}, or a subdivision from
Theorem~\ref{th:upper} with $\tw(H)=\Omega(v)$. Put $w=\tw(G)$.
Then $F_G$ admits a disjoint OR of OBDDs of size $2^{o(w)}$, whereas
the minimum DNNF size of $\neg F_G$ is $2^{\Theta(w)}$.
The minimum decision-DNNF size and the minimum FBDD size of $F_G$
are both $2^{\Theta(w)}$.
\end{corollary}

\begin{proof}
In both cases $w=\Theta(v)$ and $N$ is polynomial in $v$. The
upper bound on the disjoint OR follows from Lemma~\ref{lem:layout}
with the respective layouts. For the other direction form the CNF
\[
     \varphi_G(y)=\bigwedge_{ij\in E(G)}(y_i\vee y_j)
                 =\neg F_G(\neg y).
\]
Its clauses are distinct and have size two. Every variable occurs
at most three times. Discarding isolated vertices does not affect
the width here. By \cite[Corollary 8.5]{acms}, every DNNF for
$\varphi_G$ has size $2^{\Omega(w)}$. Complementing the input
literals preserves size and decomposability, giving the same
bound for $\neg F_G$.

A decision-DNNF for $F_G$ yields a DNNF for its complement with
linear overhead. Complement the leaves, replace each decomposable
conjunction by the OR of the complemented children, and keep each
decision with both continuations complemented. Process each gate
once. The complemented continuations still omit the decision variable.
An FBDD is a special case via the decision construction in the
introduction. Finally, storing the $v$ host bits and scanning the
path interiors gives an OBDD of size $N2^{O(v)}$ for either output
polarity. This supplies all the matching upper bounds.
\end{proof}

For a quantitative comparison let $t$ denote any of the three
minimum sizes of order $2^{\Theta(w)}$ in Corollary~\ref{cor:neg}.
For every fixed $a,b\ge0$,
\[
   \logb\!\left(\frac{t}{N^a s(G)^b}\right)
   =\logb t-a\logb N-b\logb s(G)=\Theta(w),
\]
since $\logb N$ and $\logb s(G)$ are both $o(w)$. Thus on these
monotone 2-DNFs with at most three occurrences per variable, each
target size exceeds every fixed polynomial in $N$ and $s(G)$.
Whether $s(G)$ itself can be polynomial in $N$ for the constructed
family remains open.

\paragraph{Variable order.}
A disjoint OR in a common variable order would be an unambiguous
OBDD, already subject to the $2^{\Omega(\operatorname{pw}(G))}$
lower bound of \cite[Corollary 7.5]{acms}, where pathwidth is
at least treewidth. For ordinary OBDDs the graph bounds of Razgon
\cite[Theorem 14]{razgon} for $\varphi_G$ transfer directly by swapping
the two branches at every decision and interchanging the sinks.

\paragraph{Related separations.}
Beame et al.\ \cite[Corollary 3.8]{blrs13} give a general separation
between d-DNNFs and decision-DNNFs. Their Theorem~3.4 also simulates
decision-DNNFs for monotone DNFs of fixed term width by FBDDs of
polynomial size. Bova et al.\ \cite[Theorem 9]{bcms} separate DNNFs
from d-DNNFs.

For complementation, the public formalization of the result of
Arenas, Broadrick, Liew and Van den Broeck \cite{ablv} records a
linear versus exponential separation. In their construction let
$B_i$ indicate the presence of a violated edge of
color $i$ in a properly three-edge-colored cubic graph. The function
accepts exactly when one or two colors occur. Its three disjoint
cases are $B_i\wedge\neg B_{i+1}$ with indices modulo three.
Each case can use an order along the alternating cycles of its two
colors. The graph formula $F_G$ also accepts inputs
exhibiting all three colors. It is monotone and its zero set consists
exactly of independent sets. Corollary~\ref{cor:neg} concerns this
restricted family and follows from the subdivision upper bound
and the known CNF lower bound.

\section{What remains open}

The lower bound loses a factor $(w/N)^2$ in the exponent. The
subdivision construction shows that some loss is necessary, but it
does not determine its magnitude. For instance, can one prove
$\logb(2s(G))=\Omega_\Delta(w^2/N)$ for all bounded-degree graphs?
In the matching argument a sufficient step would be to obtain
$\ln(8M)=\Omega(r^2/m)$ in Theorem~\ref{th:matching} without
restricting the number of different split sets.

The calculation in Section~\ref{sec:walsh} locates one obstacle.
Write $d$ for the number of distinct split sets in the product sum.
If $\ln(8d)\le r^3/(45000m^2)$, the choice $\alpha=r/(300m)$
already gives the stronger inequality
\[
                      \ln(4M)\ge\frac{\ln 2}{300}\,\frac{r^2}{m}.
\]
Indeed, this is the second case of the proof of
Theorem~\ref{th:matching}. The cubic exponent enters when we
pay for all split sets in the union bound.

A separate question concerns the absolute size of the easy
subdivisions. The proof gives a subexponential upper bound relative
to the host order. It does not give a polynomial bound in the
subdivided order. Can one achieve polynomial size while keeping
maximum degree three and treewidth at least a fixed positive power
of the number of vertices?

\paragraph{Use of AI.}
OpenAI Codex helped develop the mathematical arguments, drafted the
manuscript and checked proofs and references. Anthropic's Claude
reviewed successive drafts and performed additional checks on small
instances. The proofs do not depend on these computations.

\appendix
\section{Subcubic hosts of linear treewidth}\label{app:hosts}

For completeness we give a direct existence argument for the hosts
used in Theorems~\ref{th:upper} and~\ref{th:pair}.

\begin{lemma}\label{lem:hosts}
There is a constant $\alpha>0$ such that for every sufficiently large
integer $b$ there is a simple graph $J$ on $b$ vertices with maximum
degree at most three and $\tw(J)\ge\alpha b$.
\end{lemma}

\begin{proof}
Put $n=\lfloor b/32\rfloor$. On $n$ vertices take 16 independent
uniform random permutations. Join each vertex to its image under each
permutation, discarding loops and repeated edges. The resulting graph
$R$ has maximum degree at most 32.

Fix disjoint sets $A,B$ of size at least $n/4$ each. The image of
$A$ under a uniform permutation is a uniform subset of size $|A|$.
By sampling without replacement, the probability that it avoids $B$
is at most $(1-|B|/n)^{|A|}\le (3/4)^{n/4}$. If there is no edge
between $A$ and $B$, all 16 images avoid $B$. There are at most
$3^n$ ordered pairs of disjoint sets, so the probability that some
such pair has no edge between its sides is at most
\[
                 3^n(3/4)^{4n}=(243/256)^n<1.
\]
Fix an $R$ in which every such pair has an edge between its sides.

In any tree decomposition of $R$, assign each vertex to a bag
containing it. There is a bag $Z$ such that every component of the
decomposition tree after deleting its node has at most $n/2$ assigned
vertices. Indeed, move towards any component with more than half the
weight until none exists. No tree edge can be traversed twice.
By connectedness of bag occurrences and coverage of edges, each
component of $R-Z$ lies in one of these tree components and hence has
order at most $n/2$.

If $|Z|<n/4$, choose a union of components of $R-Z$ of order between
$n/4$ and $n/2$. A single component suffices if one has order at
least $n/4$. Otherwise accumulate components until reaching $n/4$.
The remaining components contain at least $n/4$ vertices, contradicting
the choice of $R$. Thus $\tw(R)\ge n/4-1$.

Replace each vertex by a path on 32 vertices, extending one path by
$b-32n$ vertices. Attach the edges incident to each original vertex
at distinct vertices of its path. This gives a simple subcubic graph
$J$ on $b$ vertices. Contracting the paths recovers $R$, so
$\tw(J)\ge n/4-1=\Omega(b)$.
\end{proof}

\end{document}